\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,needspace,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\ii}{\mathrm i}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Hh}{\mathcal H}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\hess}{\nabla^2}
\newcommand{\Zr}{Z_{\mathrm{reg}}}

\hypersetup{pdftitle={The sharp lower bound for nodal length on surfaces},pdfauthor={Zirun Nie},pdflang={en}}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
The sharp lower bound for nodal length on surfaces\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.1, 27 December 2026
\end{center}

\noindent\textbf{Abstract.}
We determine the sharp constant \(1/\pi\) in Savo's lower
bound for nodal length on closed surfaces and prove different
remainder estimates for the three signs of the Euler characteristic.
For a real eigenfunction of frequency \(k\) on a fixed surface of
area \(V\), write \(L\) for its nodal length and
\(D=k(\pi L-kV)\). If \(\chi>0\), then
\(\liminf D/\log k\ge\pi\chi/4\), with equality on the round
sphere and projective plane. If \(\chi=0\), then
\(\liminf D\ge\|K\|_{\dot H^{-1}}^2/8\) for the Gauss curvature
\(K\). We characterize equality in conformal coordinates.
If \(\chi<0\), the length itself exceeds \(kV/\pi\) by a positive
constant at high frequency. The proof combines an angular energy
identity with a quantitative plane wave estimate on wavelength
disks. A correction to the spectral projection of the stress tensor
produces the even entropy equations for unoriented lines, whose
planar zero-states admit only positive singularities. In all
dimensions we also obtain sharp gradient moments on the nodal set.

\section{The optimal constant}

Let \(M\) be a smooth closed connected Riemannian surface of area
\(V\), and let \(u\) be a nonzero real eigenfunction,
\[
                     -\Delta u=k^2u,\qquad k>0 .
\]
Write \(Z=\{u=0\}\), \(L=\Hh^1(Z)\), and let \(K\) be the Gauss
curvature. The lower bound of order \(k\) goes back to
Brüning \cite{Bruening} and independently to Yau
(see \cite[p.~1133]{HS}). Savo
\cite{Savo,SavoSurvey} obtained the universal bound \(L>kV/11\)
at sufficiently high frequency and suggested \(1/\pi\) as a
possible optimal constant. Levitin, Mangoubi and Polterovich
\cite[after Theorem 4.2.7]{LMP} posed the problem of determining
the optimal constant.

\begin{theorem}\label{surface}
On every fixed smooth closed connected surface,
\[
                  L\ge \frac{kV}{\pi}
\]
for all sufficiently large \(k\). More precisely, put
\(D(u)=k(\pi L-kV)\).
\begin{enumerate}
\item On a flat surface \(D(u)\ge0\) for every \(k>0\).
Equality occurs precisely when the lift of \(u\) to the Euclidean
plane is \(a\cos(k\langle x,e\rangle+b)\) for a unit vector \(e\).
\item If \(M\) is nonflat, then \(\liminf_{k\to\infty}D(u)>0\).

\item If \(\chi(M)=0\), then
\[
        \liminf_{k\to\infty} D(u)
                  \ge \tfrac18\|K\|_{\dot H^{-1}(M)}^2 .
\]
The constant is optimal even among nonflat tori. Equality
is characterized in Theorem~\ref{lowerorder}.
\item If \(\chi(M)>0\), then
\[
        \liminf_{k\to\infty}\frac{D(u)}{\log k}
                             \ge \frac{\pi}{4}\chi(M).
\]
Equality holds on both round surfaces of positive Euler characteristic.
\item If \(\chi(M)<0\), then for some \(c_M>0\),
\[
                  L\ge kV/\pi+c_M
\]
for all sufficiently large \(k\).

\end{enumerate}
The limits range over all real eigenfunctions on \(M\).
\end{theorem}

In particular \(1/\pi\) is also the supremum of the constants
in the formulation with a strict inequality. On the square torus
\((\R/2\pi\mathbb Z)^2\), \(u(x,y)=\sin(mx)\) has \(2m\) nodal
circles of length \(2\pi\), giving equality for every integer \(m>0\).
Theorem~\ref{surface} concerns the lower bound. The matching order
in the upper bound for smooth surfaces was established in
\cite{Upper}. For unrestricted frequencies, even on hyperbolic
surfaces of fixed genus two, every positive value of \(L/(kV)\)
occurs (Proposition~\ref{hyper}).

A first estimate valid at all frequencies is
\begin{equation}\label{explicit}
 \pi L\ge k V-\frac{\pi^2-4}{8k}\int_M K_-\,\dd V,\qquad
                         K_-=\max\{-K,0\}.
\end{equation}
In particular the sharp constant holds for \(K\ge0\) at every
frequency. For \(K\) of changing sign, the error in \eqref{explicit}
is of the very order at which the distinction between flat and
nonflat surfaces occurs in Theorem~\ref{surface}. We retain a positive
integral in the same calculation. A bound on that integral controls
the change of the gradient direction on the parts of each wave
where neither the value nor the gradient is too small. Averaging
the direction there produces a line field. Its existence and its
variation give a lower bound for the excess in terms of curvature.

For the correction terms, the key distinction is already visible
in a disk. Lines through the center give a radial pattern of
positive winding. A pattern of negative winding can be drawn with
comparable Dirichlet energy, but its lines must bend. We prove
that small excess forces the limiting lines to follow geodesics.
This gives the sharp curvature cost and the sharp energy per
positive turn. To exclude a negative total winding we must also
handle energies much larger than \(\log k\). At that scale a
bounded-energy limit is unavailable. We instead identify a family
of approximate conservation laws on wavelength disks and use
the planar structure theorem of Goldman, Merlet, Pegon and Serfaty
\cite{GMPS} on larger disks shrinking to points.

The first version gave the curvature coefficient \(1/(5\pi)\)
and a logarithmic lower bound with coefficient greater than
\(|\chi(M)|/5\) for both signs. The argument here separates
the two signs, gives the optimal coefficients for
\(\chi(M)\ge0\), and changes the order of the lower bound for
\(\chi(M)<0\). The gradient moment estimates in
Section~\ref{moments} include the constant \(\pi/8\) in the
Hezari--Sogge inequality for nonnegative Ricci curvature.

\section{An angular estimate for the length}\label{secangle}

On the set where \(u\ne0\) and \(\nabla u\ne0\), put
\begin{equation}\label{coordinates}
 t=|u|,\quad s=|\nabla u|/k,\quad
 R=(t^2+s^2)^{1/2},\quad
 \theta=\arctan(s/t),\quad e=\nabla t/|\nabla t|.
\end{equation}
The angle is in \((0,\pi/2)\). At zeros of the gradient alone
we set \(\theta=0\), and at regular zeros of \(u\) set
\(\theta=\pi/2\). Values on the remaining null set can be chosen
arbitrarily. Define
\[
 W(\theta)=\frac{\theta^2-\sin^2\theta}{2},\qquad
 G(\theta)=\frac{\cos\theta\,(\theta-\sin\theta\cos\theta)}
                         {\sin^3\theta}.
\]
Thus \(W\) increases from zero to \((\pi^2-4)/8\), and \(G\)
is strictly positive on \([0,\pi/2)\), with \(G(0)=2/3\)
and a simple zero at \(\pi/2\).

\begin{proposition}\label{deficit}
Every such eigenfunction satisfies
\begin{equation}\label{positive}
    D(u)\ge \int_M G(\theta)|\nabla\log R|^2\dd V
                  +\int_M W(\theta)K\dd V .
\end{equation}
The first integral is over the regular set of \eqref{coordinates}.
\end{proposition}

\begin{proof}
We give a regularization that also explains the coefficient at
a singular zero. In each nodal domain replace \(s\) by
\(s_\delta=(|\nabla t|^2/k^2+\delta^2)^{1/2}\), and use
\(R,\theta,s\) temporarily for the regularized variables.
Set
\[
 a=|\nabla\theta|^2,\quad b=|\nabla\log R|^2,\quad
 c=\langle\nabla\theta,\nabla\log R\rangle,\quad
 M_0=s(\Delta s+k^2s)/R^2 .
\]
The identities \(R^2\nabla\theta=t\nabla s-s\nabla t\) and
\(R^2\nabla\log R=t\nabla t+s\nabla s\) give
\begin{align}
 \Delta\theta&=-2c+\cot\theta\, M_0,\notag\\
 \Delta\log R&=-k^2+a-b+M_0,\notag\\
 a&=k^2(1-\delta^2/s^2)+2\cot\theta\,c-\cot^2\theta\, b.
                                                        \label{polar}
\end{align}
The last identity follows by squaring
\(\nabla\theta=\cot\theta\,\nabla\log R-\nabla t/s\).

Choose an orthonormal frame whose first vector is \(e\) at a
regular point, and write \(H=\hess t\) in this frame.
With \(\beta=|\nabla t|/(ks)\le1\), Bochner's formula gives
\begin{equation}\label{bochner}
 R^2 M_0=\frac{|H|^2-\beta^2|He|^2}{k^2}
                  +\frac{\Ric(\nabla t,\nabla t)}{k^2}
                  +k^2\delta^2 .
\end{equation}
Since \(\tr H=-k^2 t\), in dimension two we have
\[
 |H|^2-\beta^2|He|^2\ge H_{22}^2+H_{12}^2
            =|He+k^2te|^2,\qquad
 R\nabla R=\frac{\beta s}{k}(He+k^2te).
\]
Consequently
\begin{equation}\label{trace}
            M_0\ge\frac b{\sin^2\theta}
                  +K\,\frac{|\nabla t|^2}{k^2R^2}.
\end{equation}
The bound extends to critical points by continuity of its two sides.

Consider the vector field
\begin{equation}\label{field}
 X=\theta\nabla\theta+B(\theta)\nabla\log R,\qquad
 B(\theta)=\frac{W(\theta)}{\sin^2\theta}-\theta\cot\theta .
\end{equation}
The identity \(B'+2\cot\theta(1+B)-2\theta=0\)
cancels the mixed term \(c\) in \eqref{polar}. The result is
\[
 \divg X=k^2-k^2(1+B)\delta^2/s^2+
       [-B-\cot^2\theta(1+B)]b+
               \frac{W(\theta)}{\sin^2\theta}M_0 .
\]
Using \eqref{trace}, the combined coefficient of \(b\) is
\(G(\theta)\). Thus
\begin{equation}\label{regular}
 \divg X\ge k^2+G(\theta)b+
 K\,\frac{W(\theta)}{\sin^2\theta}
                       \frac{|\nabla t|^2}{k^2R^2}
           -k^2(1+B)\delta^2/s^2 .
\end{equation}

On each side of a regular nodal arc the outward normal derivative
of \(\theta\) is \(|\nabla u|/s\). The two normal derivatives of
\(\log R\) cancel. The total flux is therefore
\(\pi\int_Z |\nabla u|/s\,\dd\Hh^1\), at most \(\pi k L\).
For fixed \(\delta>0\) the field is bounded, so one may remove
small disks about the finitely many singular zeros, use the
divergence theorem and then shrink the disks. Here we use the
nodal structure theorem of Cheng \cite{Cheng}.
As \(\delta\to0\) the curvature integrand converges almost
everywhere to \(W(\theta)K\) and is uniformly dominated by
\(C|K|\). The last term tends to zero in \(L^1\) by boundedness
of \(1+B\) and its vanishing at zero angle.
Fatou's lemma on the nonnegative term proves \eqref{positive}.
\end{proof}

Suppose \(K=0\) and equality holds in the length bound.
By \eqref{positive}, \(R\) is constant wherever both \(u\) and
\(\nabla u\) are nonzero. The gradient of the smooth function
\(R^2\) then vanishes everywhere by continuity, and \(R\) is a
positive constant. On the regular set, in the frame above,
\[
              H_{11}=-k^2t,\qquad H_{12}=H_{22}=0.
\]
There is an open patch on which \(e\) is parallel and \(u\)
is a sinusoid along that direction. Lifting to the Euclidean
plane and using unique continuation gives the asserted form
everywhere. Conversely the nodal spacing of a descending plane
wave gives equality, for instance by passing to the flat torus
cover. This proves the flat case in Theorem~\ref{surface}.

\section{Rigidity at high frequency}\label{rigidity}

We first prove a curvature bound that suffices for the
high-frequency inequality. Define
\[
 \|K\|_{\dot H^{-1}(M)}
  =\sup\left\{\left|\int_M Kf\dd V\right|:
                     f\in C^\infty(M),\ \|\nabla f\|_2\le1\right\}.
\]
The supremum is infinite when \(\int_M K\dd V\ne0\).

\begin{theorem}\label{lowerorder}
On a fixed smooth closed connected surface,
\[
        \liminf_{k\to\infty}D(u)\ge
                     \tfrac18\|K\|_{\dot H^{-1}(M)}^2 .
\]
If \(\chi(M)=0\), let \(b\) solve \(\Delta b=-K\) with zero
mean. Equality holds if and only if, on the Euclidean universal
cover of the flat metric \(e^{-2b}g_M\), the lift of \(b\)
depends on a single linear coordinate. This includes constant \(b\).
\end{theorem}

For a sequence with \(k\to\infty\) and \(D(u)\) bounded above,
Proposition~\ref{deficit} bounds the energy
\[
   E(u)=\int_M G(\theta)|d|^2\dd V,\qquad d=\nabla\log R .
\]
Here and below the variables are unregularized. In the frame
used in \eqref{trace}, the two components of \(d\) are
\(s(-H_{22},H_{12})/(kR^2)\). Differentiation of the unit vector
\(e\) therefore gives
\begin{equation}\label{transport}
 \nabla\theta=-ke+\cot\theta\,d,\qquad
 \divg e=-\frac{\langle e,d\rangle}{\sin^2\theta},\qquad
 |\nabla e|=\frac{|d|}{\sin^2\theta}.
\end{equation}
These formulas hold off a null set. Indeed, wherever
\(\nabla t=0\) and \(t>0\), the trace equation forces
\(\hess t\ne0\), so the critical set there lies locally in
a smooth curve.

\begin{lemma}\label{equid}
For every smooth \(h\) on \([0,\pi/2]\), put
\(\bar h=(2/\pi)\int_0^{\pi/2}h(x)\dd x\).
Then, for every \(f\in C^\infty(M)\),
\[
 k\left|\int_M f(h(\theta)-\bar h)\dd V\right|
    \le C_h\big(\|\nabla f\|_1+E(u)^{1/2}\|f\|_2\big).
\]
\end{lemma}

\begin{proof}
Let \(\psi(x)=\int_0^x(h(y)-\bar h)\dd y\).
It vanishes at both endpoints. By \eqref{transport},
\[
 \divg(\psi(\theta)e)
    =-k\psi'(\theta)+
    \big(\psi'(\theta)\cot\theta-\psi(\theta)\csc^2\theta\big)
       \langle e,d\rangle .
\]
The coefficient in parentheses is bounded at zero by cancellation
of the simple poles and is \(O(\cos\theta)\) at \(\pi/2\).
Its square is thus at most \(C_h G(\theta)\).

The formula holds distributionally. At critical points with
\(t>0\), the factor \(\psi(\theta)/s\) extends as a locally
Lipschitz function of \((s,t)\), and \(se=\nabla t/k\).
At regular zeros the factor \(\psi(\theta)/t\) has the same
property and \(te=u\nabla u/|\nabla u|\). The field is bounded
at the remaining finitely many points, so the boundary terms
from their excision tend to zero. Testing against \(f\) and using
Cauchy--Schwarz proves the lemma.
\end{proof}

In particular, along a bounded-excess sequence,
\begin{equation}\label{meanK}
 \int_M W(\theta)K\dd V\ \longrightarrow\
        \left(\frac{\pi^2}{24}-\frac14\right)\int_M K\dd V.
\end{equation}
To exploit this average we must rule out loss of direction
in the limit. Averages of orthogonal projections need not be
projections. We use the fact that in two dimensions the determinant
passes to the limit when the curls of the columns are controlled.

\begin{lemma}\label{line}
Suppose \(M\) is oriented, \(k_j\to\infty\) and \(E(u_j)\)
is bounded. There exists an \(H^1\) field \(P\) of rank-one
orthogonal projections in \(TM\) satisfying
\[
           \int_M|\nabla P|^2\dd V\le C\liminf_j E(u_j)
\]
for an absolute constant \(C\).
\end{lemma}

\begin{proof}
Pass to a subsequence attaining the lower limit. Let \(J\) be
rotation by \(\pi/2\) and fix a nonnegative smooth \(\eta\)
compactly supported in \((0,\pi/2)\) with \(\bar\eta=1\).
Set
\[
     P_j=\eta(\theta_j)e_j\otimes e_j^\flat ,\qquad
                 e_j^\flat(v)=\langle e_j,v\rangle .
\]
We take divergence in the first index of an endomorphism,
\((\divg T)_b=\nabla_a T^a{}_b\).
In \(\divg(JP_j)\) the derivative of \(\eta(\theta_j)\) is
taken along \(Je_j\), so the term \(-k_j e_j\) in
\eqref{transport} disappears. On the support of \(\eta\) and
its derivative, both \(G\) and \(\sin\theta\) are bounded below.
Since \(J\) is parallel, \eqref{transport} gives
\begin{equation}\label{curl}
         \|\divg(JP_j)\|_2^2\le C E(u_j).
\end{equation}
The field is zero locally at regular nodal and nonnodal critical
points. Excision of the singular zeros again gives the distributional
estimate.

Take a weak-* limit \(P\) in \(L^\infty\) along a subsequence.
It is self-adjoint, positive semidefinite and, by
Lemma~\ref{equid}, has trace one. In oriented isothermal coordinates
\(J\) is the usual constant rotation, and self-adjoint endomorphisms
are symmetric matrices. On a relatively compact patch, connection
terms are bounded in \(L^\infty\), so \eqref{curl} bounds both
ordinary column curls of \(P_j\) in \(L^2\).

Here is a direct proof of weak continuity of the determinant in
this setting. Multiply both columns by a smooth cutoff equal to
one near the support of the test function and extend by zero
to a flat square torus. Each resulting column can be written
\(\nabla v_j+w_j\), with \(v_j\) of mean zero and \(w_j\)
divergence free, by solving the Poisson equation for its divergence.
The \(L^2\) bound on the column bounds \(v_j\) in \(H^1\)
and \(w_j\) in \(L^2\) by orthogonality. The curl bound gives
an \(H^1\) bound on \(w_j\) by Fourier series. Thus \(v_j,w_j\)
converge strongly in \(L^2\) along a further subsequence. In
the determinant of the columns, the only remaining product of two
weakly converging factors has the form
\[
 \det(\nabla v_j,\nabla \widetilde v_j)
   =\partial_1(v_j\partial_2\widetilde v_j)
                    -\partial_2(v_j\partial_1\widetilde v_j),
\]
which also passes to the limit in distributions. Consequently
\(\det P=0\) almost everywhere, proving the projection property.

For regularity, write
\[
             P=\tfrac12 I+
                 \begin{pmatrix}a&b\\ b&-a\end{pmatrix}.
\]
The column curls \(\partial_1 b-\partial_2 a\) and
\(-\partial_1 a-\partial_2 b\) are locally in \(L^2\).
The squared symbol of this system is \(|\xi|^2 I\) in the sense
of the product of the adjoint symbol with the symbol. Applying
a cutoff and Fourier transformation gives \(P\in H^1\).
At almost every point, in an oriented orthonormal frame
diagonalizing \(P\), the derivatives of \(P\) are symmetric
and off diagonal by differentiation of \(P^2=P\). Hence
\[
               |\nabla P|^2=2|\divg(JP)|^2 .
\]
Weak lower semicontinuity in \eqref{curl} proves the estimate with
a constant independent of the metric.
\end{proof}

\subsection{The sharp cost of a change in direction}\label{cost}

Write \(P_e=e\otimes e^\flat\) on the regular set. We strengthen
the energy estimate in Lemma~\ref{line} by testing different
angular profiles. We use a local version to allow a later
change of scale.

\begin{lemma}\label{localcost}
On a fixed open surface patch let the metrics converge smoothly
on compact sets to a smooth metric. Suppose the frequencies tend
to infinity and the energies on the patch are bounded. Assume, for
one smooth profile of compact support in \((0,\pi/2)\) and mean
one, that \(\eta(\theta_j)P_{e_j}\) tends distributionally to an
\(H^1_{\rm loc}\) field \(P\) of rank-one projections. Then
\[
  P\divg(JP)=0,\qquad
  \liminf_j E(u_j)\ \ge\
   \frac18\int|\divg(JP)|^2\dd V
   =\frac1{16}\int|\nabla P|^2\dd V .
\]
Here all integrals are on the patch, and the sign of the local
rotation \(J\) is immaterial.
\end{lemma}

\begin{proof}
The limit for any other smooth compactly supported profile
\(h\) is \(\bar h P\). In fact, for a profile of mean zero let
\(\psi\) be its primitive vanishing at zero, so \(\psi\) also
has compact support in the open angle interval. By \eqref{transport},
\[
 \nabla(\psi(\theta)e)=-k h(\theta)P_e+O_h(\sqrt G |d|).
\]
Here and below, formulas with smooth angular cutoffs hold
distributionally across the singular zeros. For this identity,
the field is bounded and its derivative off the finite exceptional
set is locally integrable. Shrinking circles remove the boundary
terms. Subtracting \(\bar h\eta\) gives the assertion.

Set \(v=h\cot\theta\), where \(h\) now has mean one.
With \(d_1=\la d,e\ra\), \(d_2=\la d,Je\ra\), differentiation
in the frame \(e,Je\) gives
\begin{equation}\label{twoentries}
 \divg(Jh(\theta)P_e)
         =v'(\theta)d_2 e-h(\theta)\csc^2\theta\,d_1 Je .
\end{equation}
Indeed the components of the derivative of \(e\) in the
\(Je\) direction along \(e,Je\) are \(d_2/\sin^2\theta\) and
\(-d_1/\sin^2\theta\), respectively.

The first term tends to zero in distributions. This cancellation
uses that \(d\) is a gradient. With \(\ell=\log R\) we have
\[
 \mathrm d(v(\theta)\,\mathrm d\ell)
             =-k v'(\theta)d_2\,\mathrm dV .
\]
Test by \(\la e,F\ra\) for a smooth compactly supported vector
field \(F\), extending the test with an angular cutoff equal to
one near the support of \(v\). After integration by parts the
pairing with the first term in \eqref{twoentries} is bounded by
\[
         \frac{C_{h,F}}k\big(E^{1/2}+E\big).
\]
In this calculation \(|\nabla e|\le C_h |d|\) on the support of
\(v\), where \(G\) is bounded below. A logarithmic cutoff with
vanishing \(L^2\) cost at the singular points justifies the
integration by parts, since \(v(\theta)\,\mathrm d\ell\) is in
\(L^2\). The cutoff is removed at each fixed frequency.

Along a subsequence attaining the lower limit \(E_0\), the second
term of \eqref{twoentries} and Cauchy--Schwarz give
\[
 \left|\int\la \divg(JP),F\ra\dd V\right|^2
 \le E_0\,\overline{\left(\frac{h^2}{G\sin^4}\right)}
        \int\la (I-P)F,F\ra\dd V .
\]
Here the bar denotes angular average as in Lemma~\ref{equid}.
We used the profile limit just proved for the matrix factor
\(I-P_e\). By \(L^2\) density the inequality implies that
\(P\divg(JP)=0\). The optimal factor is obtained by cutting off
\(G(y)\sin^4y\) near both endpoints and normalizing its mean.
Indeed
\[
 \frac2\pi\int_0^{\pi/2}G(y)\sin^4 y\dd y
   =\frac2\pi\int_0^{\pi/2}
       (y-\sin y\cos y)\sin y\cos y\dd y=\frac18 .
\]
The factor tends to eight. The pointwise norm identity in
Lemma~\ref{line} gives the result.
\end{proof}

The first assertion has a geometric interpretation. In a frame
diagonalizing \(P\) at the point, write \(\xi\) for the off-diagonal
one-form of \(\nabla P\). Then \(\divg(JP)=(-\xi_1,\xi_2)\),
so \(\xi_1=0\). Wherever \(P\) has a smooth unit representative,
its integral curves are geodesics.

\begin{proof}[Proof of Theorem~\ref{lowerorder}]
First work on an oriented surface. If the lower limit is finite,
choose a sequence attaining it and apply Lemma~\ref{line}. In a
local oriented orthonormal frame \(E_1,E_2\), write \(P\) as in
the matrix representation of Lemma~\ref{line} with entries \(a,b\), and put
\[
       z=2(a+\ii b),\qquad
       \omega=\langle\nabla E_1,E_2\rangle,\qquad
       \alpha=\operatorname{Im}(\bar z\,\mathrm dz)+2\omega .
\]
The projection identity gives \(|z|=1\). A frame rotation by
\(\gamma\) changes \(z\) to \(e^{-2\ii\gamma}z\) and
\(\omega\) to \(\omega+\mathrm d\gamma\). Thus \(\alpha\)
is a global \(L^2\) one-form with
\(|\alpha|^2=2|\nabla P|^2\), as is seen in a frame with
vanishing connection at the point. In distributions,
\[
 \mathrm d\operatorname{Im}(\bar z\,\mathrm dz)
     =2\,\mathrm d(\operatorname{Re}z)\wedge
           \mathrm d(\operatorname{Im}z)=0 .
\]
Indeed the first identity follows by smooth local approximation
in \(H^1\), and the second from tangency of the derivatives
to the unit circle. The structure equation now gives
\(\mathrm d\alpha=2\,\mathrm d\omega=-2K\,\mathrm dV\).

In the diagonal frame used at the end of Lemma~\ref{localcost}
we have \(\alpha=2\xi\), \(X:=\divg P=(\xi_2,0)\), and hence
\(\alpha=2*X^\flat\). In particular \(\divg X=-K\).
When \(\chi(M)=0\), integration by parts gives, for the mean-zero
solution \(\Delta b=-K\),
\[
 \|X\|_2^2=\|\nabla b\|_2^2+\|X-\nabla b\|_2^2,\qquad
                \|K\|_{\dot H^{-1}(M)}=\|\nabla b\|_2.
\]
Since \(\int_M K\dd V=0\), the curvature term in \eqref{meanK}
vanishes in the limit. Equations \eqref{positive} and
\eqref{meanK} and Lemma~\ref{localcost} now give the sharper
conclusion
\[
          \liminf_{k\to\infty} D(u)\ \ge\
                 \tfrac18\|X\|_2^2\ \ge\
                 \tfrac18\|K\|_{\dot H^{-1}(M)}^2 .
\]
For nonorientable \(M\) take the oriented double cover. The
deficit doubles and \(b\) lifts to the mean-zero solution there.
If \(\chi(M)\ne0\), the integral of the curvature on the oriented
cover already contradicts the existence of \(P\).

Suppose now that equality holds with finite right side. Then
\(X=\nabla b\) almost everywhere. In the diagonal frame the
components of \(\nabla P\) are fixed by \(X\), since
\(\xi_1=0\) and \(\xi_2=X_1\). It follows that \(P\) is parallel
for the flat metric \(\widehat g=e^{-2b}g_M\). Indeed, the change
of connection on vectors is
\[
 \widehat\nabla_Y-\nabla_Y=B_Y,\qquad
 B_Y Z=-Y(b)Z-Z(b)Y+\la Y,Z\ra\nabla b .
\]
Since \(\nabla b=(\xi_2,0)\), the commutator \(B_Y P-P B_Y\)
has both off-diagonal entries \(-\xi_2 Y_2\) and zero diagonal.
It cancels \(\nabla_Y P\). This computation holds for weak
derivatives, and the curvature of \(\widehat g\) vanishes by
\(K+\Delta b=0\). On the Euclidean universal cover \(P\) is
therefore a constant projection. Since \(P\nabla b=\nabla b\),
the lift of \(b\) depends on just one linear coordinate.

Conversely, work on the flat oriented torus cover and choose
orthonormal Euclidean coordinates so that \(b=b(x)\).
For nonconstant \(b\), the projection of the lattice onto the
\(x\)-axis is a nontrivial discrete group, since it consists of
periods. Every deck transformation preserves the distinguished
line direction determined by the gradient at a noncritical point.
For constant \(b\) choose any rational circle direction invariant
as a line under the deck group. Such a direction on a flat Klein
bottle is given by the fixed axis of the linear reflection, which
preserves the translation lattice. In fact twice the orthogonal
projection of a lattice vector onto this axis is the sum of the
vector and its reflected image. In both cases \(x\) is a
coordinate on a base circle, and passing to the original surface
requires at most invariance under a circle isometry of order two.

Put \(\mathrm dt=e^{b(x)}\mathrm dx\) and \(a(t)=e^{b(x)}\).
The metric becomes \(\mathrm dt^2+a(t)^2\mathrm dy^2\).
Write \(H\) for the Euclidean period of \(y\) on a fiber, allowing
a translation of \(y\) after one circuit of the base. Functions of
\(t\) satisfy the one-dimensional eigenvalue equation
\[
    (a u')'+k^2a u=0.
\]
There are invariant periodic eigenfunctions with \(k\to\infty\).
Indeed the periodic self-adjoint operator in \(L^2(a\dd t)\)
has compact resolvent and commutes with the base isometry, whose
invariant subspace is infinite dimensional. Write \(c=a'/a\),
\(w=\sqrt a\,u\) and \(Q=c'/2+c^2/4\). Then
\(w''+(k^2-Q)w=0\). The phase \(\phi=\arg(w'/k+\ii w)\)
is increasing for large \(k\), with
\[
                  \phi'=k-(Q/k)\sin^2\phi .
\]
At the zeros \(t_j\) it crosses multiples of \(\pi\).
On the base circle every smooth periodic weight \(f\) and every
bounded piecewise continuous \(\pi\)-periodic function \(B\) of
mean zero satisfy
\[
                    \int f B(\phi)\dd t=O_{f,B}(k^{-2}).
\]
Indeed, with \(C\) a mean-zero periodic primitive of \(B\),
integration by parts gives
\(\int fB(\phi)=-k^{-1}\int f'C(\phi)+O(k^{-2})\).
A second application to \(C\) proves the bound.
Take \(B(t)=\pi(\lfloor t/\pi\rfloor+1/2)-t\). Its jumps and
then the same estimate applied to \(\sin^2t-1/2\) give
\[
 \pi\sum_j a(t_j)
     =\int a\phi'\dd t+O(k^{-2})
     =k\int a\dd t-\frac1{2k}\int aQ\dd t+O(k^{-2}).
\]
On the torus the length of each fiber is \(H a(t_j)\).
Since \(\int aQ=-\frac14\int a c^2\), we obtain
\[
     D(u)\longrightarrow\frac H8\int a c^2\dd t
                        =\frac18\int_M|\nabla b|^2\dd V
\]
with both sides computed on the torus. Passing to a quotient
divides both sides by its covering degree. This proves the
criterion and the optimality of \(1/8\).
\end{proof}

For example, on the square torus with metric
\(e^{2\cos x}(\mathrm dx^2+\mathrm dy^2)\) the sharp lower
limit is \(\pi^2/4\), since the Dirichlet integral is conformally
invariant. If \(\cos x\) is replaced by \(\cos x+\cos y\), the
gradients point in two independent directions and the lower limit
is strictly larger than \(\pi^2/2\).

\subsection{The range at unrestricted frequency on hyperbolic surfaces}

The curvature assumption in the all-frequency result has real
content. Even equality by itself does not force flatness at a
single frequency.

\begin{proposition}\label{hyper}
As the metric and the eigenfunction vary on closed hyperbolic
surfaces of genus two, \(L/(kV)\) takes every positive value.
\end{proposition}

\begin{proof}
For \(\ell>0\) form a hyperbolic one-holed torus \(S_\ell\)
by identifying the cuffs of length one in a pair of pants of
boundary lengths \(1,1,\ell\), with fixed twist. Double it along
the remaining geodesic boundary to obtain \(M_\ell\) of area
\(4\pi\). The positive first Dirichlet eigenfunction of \(S_\ell\)
extends oddly to a smooth eigenfunction on \(M_\ell\). Indeed
the normal derivatives match across the seam, giving a weak
eigenfunction there, and elliptic regularity applies. Its nodal
set is exactly the seam, so the ratio is
\[
             \frac{\ell}{4\pi\sqrt{\lambda_1^D(S_\ell)}} .
\]
This is continuous for \(0<\ell<\infty\) by smooth dependence
of the pants metrics on their lengths and the Rayleigh principle.

For small \(\ell\) the shortest separating geodesic multicurve
has length \(\ell\). Each simple closed geodesic other than a cuff
crosses a cuff, and the collar lemma gives a uniform positive
lower bound on its length when all cuffs have length at most one.
The lower bound for the first positive eigenvalue in
\cite[Theorem 1]{WX} therefore gives
\(\lambda_1^D(S_\ell)\ge\lambda_1(M_\ell)\ge c\ell\).
Thus the ratio tends to zero as \(\ell\downarrow0\).
For every \(\ell\) the length-one geodesic in \(S_\ell\)
has a collar of fixed positive width disjoint from the seam,
by the disjoint collar theorem \cite[Lemma 2]{WX}. A fixed
nonzero test function supported in this standard collar gives
\(\lambda_1^D(S_\ell)\le C\). The ratio tends to infinity as
\(\ell\to\infty\), proving the assertion.
\end{proof}

\section{Control of the direction at one wavelength}\label{sec:wl}

A small excess on a disk should make the solution there close
to a plane wave. There are two obstacles. The weight \(G\) vanishes
on the nodal set, and the direction of the gradient is undefined
at a crest. We first bound the growth of the solution. We then
estimate the variation of a tensor which reads the same direction
at a zero and at a crest.

Use the metric \(g_k=k^2 g_M\) throughout this section. Its curvature
is bounded by \(C_M k^{-2}\), the equation is \(\Delta u+u=0\), and
\(\int G(\theta)|d|^2\) on each patch is unchanged by the scaling.
After scaling, \(R^2=u^2+|\nabla u|^2\) and \(d=\nabla_{g_k}\log R\). Put
\[
 S=\nabla u\otimes\mathrm du-u\hess u,\qquad
 A=R^{-2} S
 \qquad(R>0),
\]
raising one index as needed. A plane wave gives a constant orthogonal
projection \(A\) of rank one. For every solution,
\begin{equation}\label{stress}
 \tr A=1,\qquad
 \divg A=-2A d-K_{g_k}\,u\,\mathrm du/R^2 .
\end{equation}
Indeed the Hessian terms cancel in the divergence of \(S\), leaving
\(-u\Ric(\nabla u,\cdot)\). All projections below are orthogonal.

\begin{lemma}\label{wl}
There exist \(r>0\), \(C<\infty\) and \(\delta>0\) depending only
on \(M\) such that the following holds for large \(k\). Set
\[
   E_x=\int_{B_{g_k}(x,1)}G(\theta)|d|^2\dd V_{g_k},
   \qquad b_x=\sqrt{E_x}+k^{-2}.
\]
If \(E_x\le\delta\), then on \(B_{g_k}(x,r)\) the function \(R\)
is positive, the larger eigenvalue of \(A\) is simple and its
projection \(P^\circ\) satisfies
\[
   |d|+|A-P^\circ|+|\nabla A|+|\nabla P^\circ|\le C b_x .
\]
\end{lemma}

\begin{proof}
\emph{Control of growth.}
Here all radii are fixed in the scaled metric. A localized flux
estimate bounds the length of the nodal set in \(B_{g_k}(x,1/2)\)
by \(C(1+E_x)\). To see this, choose a smooth \(B\) on
\([0,\pi/2]\), zero near zero and one near \(\pi/2\), with
\(\int_0^{\pi/2}B(y)\cos^2y\dd y=0\). An interior bump enforces
the integral condition. Define
\[
  a(y)=\frac{\int_0^y (B(t)-B'(t)\sin t\cos t)\dd t}{\sin^2y}.
\]
Then \(a\) vanishes near zero and is \(O(\cos y)\) at the other
end, by integration by parts. In the regular set, the unregularized
identities \eqref{polar}--\eqref{trace} in dimension two give
\[
 \Delta\log R=2\cot\theta\,\la\nabla\theta,d\ra+
                         K_{g_k}\sin^2\theta.
\]
For \(Y=-B(\theta)e+a(\theta)d\), the identity
\(a'+2a\cot y=B\csc^2y-B'\cot y\) therefore gives
\[
 \divg Y=B'+(a'+2a\cot\theta)\cot\theta\, |d|^2
                              +a K_{g_k}\sin^2\theta .
\]
The coefficient of \(|d|^2\) is \(O(G)\) and
\(|Y|\le C(1+\sqrt G|d|)\). At a regular zero the outward flux
from each side is one. The field vanishes near nonnodal critical
points. Around each of the finitely many singular zeros, cut off
by functions tending to one away from the point and with gradient
tending to zero in \(L^2\), using logarithmic radial profiles.
The \(L^2\) estimate on \(Y\) removes the cutoff error. Integration
against a nonnegative cutoff equal to one on the half disk gives
the asserted length bound.

In a fixed isothermal chart centered by translation at \(x\),
rescale Euclidean coordinates by the factor \(k\) times the
conformal length factor at \(x\). The metric then converges smoothly
on fixed disks to the Euclidean metric, uniformly over a finite
choice of charts. The equation becomes \(\Delta_{\rm eucl} u+q u=0\)
with \(q\) uniformly bounded. Take a small fixed radius \(s>0\).
If \(E_x\le1\), coarea gives a circle of radius in \([s,2s]\)
meeting the zero set in at most \(C_s\) points. Choose \(s\)
so that the disk is in the half ball and the potential, after
rescaling this disk to unit size, satisfies the smallness condition
of Roy-Fortin \cite[Theorem 3.1.1]{RF}. That theorem bounds the
ratio of the suprema of \(|u|\) on two concentric subdisks of
fixed relative radii \(0<\rho_-<\rho_+<1\) by a constant independent
of the solution. We may restrict the coarea choice to a sufficiently
short fixed subinterval of \([s,2s]\), so that the largest inner
disk is strictly inside the smallest outer disk.

Normalize by the supremum on the inner disk. Interior estimates
now give smooth compactness on a fixed neighborhood of both
the center and the closed inner disk, with nonzero limit. In scaled
normal coordinates the same conclusion holds on a possibly smaller
neighborhood of the center, by unique continuation. The metric in
these coordinates differs from the Euclidean metric by \(O_M(k^{-2})\)
in each fixed smooth norm. If \(E_x\to0\) and \(k\to\infty\),
the limit is a plane wave. Indeed, on any disk where the limit
and its gradient are nonzero the weight is positive, so \(R\)
is constant there. The equality argument of Section~\ref{secangle}
and unique continuation apply. In particular the limiting \(R\)
is strictly positive.

\emph{The quantitative estimate.}
Suppose now that the asserted linear bound in \(b_x\) fails.
We can take \(E_x\to0\) and \(k\to\infty\) and work on a disk
compactly inside the preceding neighborhood. Normalize as above
and rotate the coordinates \((X,Y)\) so that the limit is a
nonzero multiple of \(\cos(X+c)\). Put \(v=u_X\) and \(w=u_Y\).
On each smaller disk the normal-coordinate error and its first
few derivatives are \(O(k^{-2})\). In particular,
\begin{equation}\label{wr}
 \|(\Delta_{\rm eucl}+1)v\|_{C^2}
  +\|(\Delta_{\rm eucl}+1)w\|_{C^2}\le C k^{-2},\qquad
 \int G(\theta)|v\nabla w-w\nabla v|^2\le C b_x^2 .
\end{equation}
For the latter bound, in a metric orthonormal frame the squared
norm of the exterior product of the gradient with its covariant
derivative, summed over the two derivative directions, is
\(|\nabla u|^2(H_{12}^2+H_{22}^2)=R^4|d|^2\) by
\eqref{trace}. Passing to ordinary derivatives costs \(O(k^{-2})\)
in the product. The tensors and derivatives in \eqref{wr} are
Euclidean.

We show locally that \(w-c_0v\) has \(L^1\) norm \(O(b_x)\)
for some bounded constant \(c_0\). Where \(u\) and \(v\) stay
away from zero, apply Poincaré to \(w/v\). Around a line on which
the limit of one of them vanishes, take a small fixed rectangle
such that the corresponding zero is a graph \(X=h(Y)\)
in its middle third. This is possible by smooth convergence and
the simple zero of the limiting function in question. For
\(t=|X-h(Y)|\) the two cases satisfy respectively
\[
 \begin{array}{c|cc}
   & |v| & G(\theta)\\ \hline
  u=0\text{ on the graph} & \asymp1 & \asymp t\\
  v=0\text{ on the graph} & \asymp t & \asymp1 .
 \end{array}
\]
On each of two fixed outer strips Poincaré gives a bounded
constant \(c_\pm\) with \(\|w/v-c_\pm\|_2\le C b_x\).
Choose a vertical segment in each strip on which the same bound
holds in \(Y\), with a changed constant. For each horizontal
line, integrate
\[
       (w/v)_X=(v w_X-w v_X)/v^2
\]
from the chosen segment on the same side. Put
\(J(Y)^2=\int G(\theta)|v w_X-w v_X|^2\dd X\).
After multiplication by \(|v(X,Y)|\), Cauchy--Schwarz bounds
the change by \(C J(Y)(1+|\log t|)^{1/2}\) in the first case
and \(C J(Y)t^{-1/2}\) in the second. Both are integrable in
\(X\), and \(\|J\|_2\le C b_x\). Thus on a smaller rectangle
\[
        w=c_-v+(c_+-c_-)\mathbf 1_{\{X>h(Y)\}}v+O_{L^1}(b_x).
\]
The coefficient of the step is \(O(b_x)\). In fact,
apply \(\Delta_{\rm eucl}+1\) distributionally and test with
a fixed smooth compactly supported function. For an appropriate
test the pairing with the operator applied to
\(\mathbf 1_{\{X>h(Y)\}}v\) tends to a nonzero number.
The limiting step has either a nonzero jump in value or a nonzero
jump in normal derivative. With the limiting graph \(X=X_0\), the distribution is
\(v_\infty'(X_0)\delta_{X_0}+v_\infty(X_0)\delta'_{X_0}\) in the transverse variable. The other pairings are \(O(b_x)\)
by \eqref{wr}. This proves the local claim across both kinds
of lines.

Interior elliptic estimates applied to \(w-c_0v\) now give
\(C^3\) control by \(C b_x\) on smaller neighborhoods. In fixed
rotated Euclidean coordinates the derivative transverse to
\((1,c_0)\) thus has this bound. The equation gives
\(u_{11}=-u+O_{C^1}(b_x)\) in the longitudinal direction.
Substitution in \(R^2,S\) gives \(d=O(b_x)\) and
\(A=\operatorname{diag}(1,0)+O_{C^1}(b_x)\) in this frame.
The spectral gap gives the derivative bound for the projection.
The argument applies around any limit point of alleged failures
in a smaller closed disk, proving the uniform assertion.
\end{proof}

\section{A positive additive gap in negative Euler characteristic}
\label{sec:negative}

\begin{theorem}\label{negative}
If \(\chi(M)<0\), there are \(c_M>0\) and \(k_M\) such that
\[
                   L\ge kV/\pi+c_M\qquad(k\ge k_M).
\]
\end{theorem}

We prove that \(E=o(k)\) would produce, after averaging, a
section of the square of the tangent line with positive winding around
each cluster of zeros. Its degree is \(2\chi(M)\). The sign in this argument
uses the structure theorem of Goldman, Merlet, Pegon and Serfaty
\cite[Theorem 1.2]{GMPS} for unoriented Aviles--Giga zero-states.
In contrast, an energy bound on a general complex section detects
the magnitude of the degree and allows both signs.

By \eqref{positive} it suffices to rule out sequences with \(E=o(k)\).
Use the oriented double cover if necessary. Retain \(g_k\) and
Lemma~\ref{wl} for the local estimates, returning to \(g_M\) when
integrating the error over the whole surface.

\subsection{An entropy estimate for the stress tensor}

In any smooth oriented orthonormal frame an even entropy is a
smooth \(2\pi\)-periodic vector function \(\Phi\) satisfying
\[
 \Phi(\gamma+\pi)=\Phi(\gamma),\qquad
 \Phi'(\gamma)=h(\gamma)p(\gamma),\qquad
 p(\gamma)=(\cos\gamma,\sin\gamma).
\]
Here \(h\) is antiperiodic under translation by \(\pi\).
This is the entropy condition for curl-free unit vector fields.
For a projection \(P^\circ=p\otimes p^\flat\), both \(\Phi(\gamma)\)
and \(h(\gamma)q(\gamma)\), \(q=Jp\), are well defined without
an orientation of the line. We write \(\Phi(P^\circ)\) for the
first vector. Let \(\beta\) be the smaller eigenvalue of \(A\).
On the good ball of Lemma~\ref{wl},
\[
        A=(1-\beta)P^\circ+\beta(I-P^\circ).
\]
The one-form \(\alpha=\la\nabla p,q\ra\) satisfies
\(|\alpha|+|\beta|+|\mathrm d\beta|\le C b_x\) in \(g_k\).
Taking the \(q\)-component of \eqref{stress} gives
\[
   (1-2\beta)\alpha(p)+\partial_q\beta
       =-2\beta\la d,q\ra+O_M(k^{-2}).
\]
Therefore, in a frame with bounded connection in the original
metric,
\begin{equation}\label{entropyflux}
 \left|\divg_{g_k}\{\Phi(\gamma)+\beta h(\gamma)q\}\right|
       \le C_\Phi\big(E_x+k^{-2}+|\omega|_{g_k}\big).
\end{equation}
Indeed \(\alpha=\mathrm d\gamma+\omega\). The first divergence
is \(h\alpha(p)+O_\Phi(|\omega|_{g_k})\), and differentiation
of the correction gives \(h\partial_q\beta\) up to the displayed
error. Thus the terms linear in the variation of the direction
cancel. Components are taken in the rescaled orthonormal frame.

To sum this estimate, choose a maximal \(r/4\)-separated set of
centers in \(g_k\), decreasing \(r\) if needed. Their unit balls
have bounded overlap, and the balls of radius \(r/2\) cover \(M\).
Call a center bad if \(E_x>\delta\). There are \(O_M(E)\) such
centers. Choose a cutoff \(0\le\xi\le1\) vanishing on balls of
radius \(r/2\) around bad centers, equal to one off their balls of
radius \(r\), with bounded gradient in \(g_k\). A product of radial
cutoffs works by bounded overlap. Wherever \(\xi\) is nonzero
the spectral projection is intrinsic and smooth. Choose a measurable
line arbitrarily on the remaining set and write \(P_k\) for the
resulting projection field.

In components of the original orthonormal frame form the flux
\(F_{\Phi,k}=\xi(\Phi(P_k)+\beta h q)\), extended by zero.
On any patch with uniformly bounded frame connection,
\begin{align}
 \|F_{\Phi,k}-\Phi(P_k)\|_{L^2(g_M)}
       &\le C_\Phi (1+E)^{1/2}/k,\label{smallflux}\\
 |\divg_{g_M} F_{\Phi,k}|
       &\le C_\Phi+H_{\Phi,k},\qquad
             \|H_{\Phi,k}\|_{L^1(g_M)}\le C_\Phi(1+E)/k .
                                                    \label{smallprod}
\end{align}
In \eqref{smallflux} sum the squared small eigenvalue on the good
balls and the area of the discarded balls. For \eqref{smallprod}
the gradient of the cutoff costs \(O(k)\) on an area \(O(E/k^2)\).
The divergence in \eqref{entropyflux} gains a factor \(k\), the
area gains \(k^{-2}\), and \(\sum_x E_x\le C E\). The connection
term gives the bounded summand. All constants can be taken uniform
in normal charts of a fixed small radius with radially transported
frames.

\subsection{Limits on an intermediate scale}

Choose \(s_k\to0\) so slowly that \((1+E)/(ks_k)\to0\).
For \emph{every} sequence of centers \(x_k\), use oriented normal
coordinates \(x=\exp_{x_k}(s_k y)\) with the frame transported
along radii. On each compact subset of the \(y\)-plane the fields
\(P_k\) have, after passage to a subsequence, a strong \(L^2\)
limit \(P_\infty\) of rank one satisfying
\begin{equation}\label{entropy0}
                      \divg\Phi(P_\infty)=0
               \quad\text{for every even entropy.}
\end{equation}

Here are details of compactness. On fixed \(y\)-disks
\eqref{smallflux} gives \(o(1)\) in \(L^2\) after division by
\(s_k\), and the rescaled divergence has \(L^1\) norm
\(O_\Phi(s_k+(1+E)/(ks_k))\) by \eqref{smallprod}. In Euclidean
coordinates the divergence formula uses the volume density times
the coordinate components of the flux. The resulting matrix acting
on frame components converges uniformly to the identity. Thus
\(\divg\Phi(P_k)\) is the sum of a term tending to zero in
\(L^1\) and the divergence of a term tending to zero in \(L^2\).
It tends to zero locally in \(H^{-1}\). Indeed the sum tends
to zero in \(W^{-1,p}\) for \(1<p<2\), by the two-dimensional
Sobolev embedding for the dual exponent. It stays bounded in
\(W^{-1,q}\) for any finite \(q>2\), since the flux is bounded.
Interpolation on disks gives the assertion.

For clarity we give the moment argument, using the trigonometric
entropies of \cite{GMPS}. In the chosen frame set
\(z_k=(P_k)_{11}-(P_k)_{22}+2\ii(P_k)_{12}=e^{2\ii\gamma_k}\).
Pass to a subsequence on which all positive powers \(z_k^m\)
have weak-* limits \(a_m\), on every compact set. For \(m\ge1\)
take the complex flux \(U=(U_1,U_2)\) given by
\[
   U_1+\ii U_2=\frac{z_k^{m+1}}{2\ii(m+1)},\qquad
   U_1-\ii U_2=\frac{z_k^m}{2\ii m}.
\]
Its derivative in \(\gamma_k\) is
\(e^{(2m+1)\ii\gamma_k}p(\gamma_k)\). Both real and imaginary
parts are even entropies. The div--curl lemma applied to \(U\)
and the rotation of \(\overline U\) passes the determinant of
\(U,\overline U\) to the weak limit. Taking the difference of
the squared moduli in the display gives
\[
       \frac{1-|a_{m+1}|^2}{(m+1)^2}
                  =\frac{1-|a_m|^2}{m^2}\quad\text{a.e.}
\]
The left side tends to zero as \(m\to\infty\), so \(|a_1|=1\).
This gives the claimed strong convergence and passes every entropy
to the limit. A diagonal subsequence defines \(P_\infty\) on the
whole plane.

\subsection{The sign of the degree}

Write \(z_\infty\) for the unit complex field of \(P_\infty\).
By \eqref{entropy0} it is a zero-state in the sense of \cite{GMPS}.
Applying Theorem 1.2 there on an exhaustion by disks gives a locally finite set \(S\) off which the
line is locally Lipschitz and constant along each of its straight
characteristics up to the first singular point. At a singularity
the line is radial either on a whole disk or on a half disk, with
a Lipschitz continuation on the opposite half. The continuous representatives agree on overlaps by density,
and the nonremovable singularities are intrinsic. The local degrees
of \(z_\infty\) are respectively two and one. In the second case
a small semicircle in the radial half turns the phase through
\(2\pi\), while the variation on the other half tends to zero.

We record two consequences specific to the whole plane. A radial
half disk extends to a radial open half-plane at regular points.
Indeed every ray in its interior except for countably many rays
misses all other singularities. Continue along those rays and use
continuity at regular points. The radial open half-planes of two
different singularities must be disjoint, since on an open
intersection radial directions about different centers disagree.
Thus \(S\) has at most two points. If it is empty all lines are
parallel, since distinct nonparallel characteristics would meet.
Also, when the distance to \(S\) tends to infinity, the oscillation
of \(z_\infty\) on unit disks tends to zero. In a disk of radius
\(R>2\) without a singularity, two lines through points of its
concentric unit disk either agree, are parallel, or meet outside
the disk. The sine of their angle is at most \(2/(R-1)\).

Fix a smooth nonnegative radial averaging kernel of integral one
supported in the open unit disk. If the convolution of \(z_\infty\)
with this kernel vanishes at the origin, \(S\ne\varnothing\).
By the preceding oscillation bound, on all sufficiently large
circles this convolution is uniformly close to \(z_\infty\).
It is therefore nonzero there with strictly positive degree.

On \(M\), the complex field \(z_k\) is a measurable section of
the tensor square of the complex tangent line. Average it at scale
\(s_k\) by parallel transport along the short radial geodesics,
using the preceding kernel in each tangent plane and the Euclidean
area there. This gives a smooth section \(Z_k\). In the rescaled
frames above, along any of the converging subsequences, \(Z_k\)
converges uniformly on compact sets to the planar convolution.
Indeed after the change of variables the distance kernels, volume
factors and transport matrices converge uniformly on compact
sets to their Euclidean counterparts. Strong local \(L^1\)
convergence handles the remaining difference.

There is a fixed integer \(N\) such that, for all large \(k\),
each zero \(x\) of \(Z_k\) admits an integer \(1\le j\le N\)
with the following properties. The closed annulus of radii
\(js_k,4js_k\) about \(x\) is zero-free, and the winding on its
inner circle in a disk frame is positive. Otherwise take a sequence
of offending zeros with the allowed upper limit tending to infinity.
The limiting convolution vanishes at the origin. Any sufficiently
large fixed integer \(j\) works for the limit and hence for the
sequence by uniform convergence, a contradiction.

Choose the largest available radius first, discard zeros inside
the chosen disk, and repeat. Every remaining center is farther
than four chosen radii from its center, and subsequent radii are
no larger. The disks are disjoint, and the procedure terminates
by the positive lower bound \(s_k\) on their radii at fixed \(k\).
The total winding is positive if any disks occur, and zero otherwise.
On the other hand the sum is \(2\chi(M)\), by the connection
calculation of Section~\ref{seclog} on the zero-free exterior.
This contradiction proves Theorem~\ref{negative}.

\section{The sharp logarithmic correction}\label{seclog}

\begin{theorem}\label{logbound}
For \(\chi(M)>0\),
\[
 \liminf_{k\to\infty}\frac{D(u)}{\log k}
                           \ \ge\ \frac{\pi}{4}\chi(M).
\]
Equality holds on the round sphere and the round projective plane.
\end{theorem}

A rank-one projection with a single turn of its doubled angle can
have half the angular energy per turn of a radial projection.
The geodesic constraint in Lemma~\ref{localcost} changes this
estimate. Its effect is essential for the constant.

\subsection{Energy of a geodesic line on a circular annulus}

\begin{lemma}\label{halfcharge}
Let \(P\) be an \(H^1\) field of rank-one projections on
\(1<|x|<e^T\), with \(P\divg(JP)=0\). Suppose its doubled angle
has degree \(m\) on almost every circle. For \(a>0\), put
\(\ell_a=a/\sqrt{1+a^2}\) and \(C_a=\pi\log(1+a^{-2})\).
Then
\[
 \frac12\int|\nabla P|^2\dd x
       \ \ge\ \pi\{m+(m-2)\ell_a\}T-C_a .
\]
\end{lemma}
\begin{proof}
Use \(s=\log |x|\) and polar angle \(t\), writing \(\gamma\)
for the angle of the line and \(\beta=\gamma-t\) modulo \(\pi\).
Derivatives of \(\gamma\) mean half the phase current of the
unit doubled angle. All functions of \(\beta\) below are smooth
and \(\pi\)-periodic, so their chain rules hold for \(H^1\)
without choosing a global lift. In these coordinates the geodesic
condition reads
\[
     \cos\beta\,\gamma_s+\sin\beta\,\gamma_t=0,
                         \qquad \int_0^{2\pi}\gamma_t\dd t=\pi m .
\]
The equation is independent of the choice of sign of the line.
For
\[
  H(\beta)=\tfrac12\log(a^2+\sin^2\beta),\qquad
  \lambda(\beta)=a^2/(a^2+\sin^2\beta)
\]
we obtain \(\partial_s H=-(1-\lambda)\gamma_t\).
The mean of \(\lambda\) over a period is \(\ell_a\), by the
substitution \(\tan\beta\). Integrating the derivative of a periodic
primitive of \(\lambda-\ell_a\) in \(t\) gives
\[
   \int_0^{2\pi}\lambda(\gamma_t-1)\dd t
                      =\ell_a\pi(m-2).
\]
Finally \(\gamma_t^2\ge\lambda(2\gamma_t-1)\).
Integrate on the cylinder, use
\(\lambda\gamma_t=\gamma_t+\partial_s H\), and bound the two
end traces by \(2\pi\operatorname{osc}H=C_a\) for their difference.
Conformal invariance identifies the integral of
\(\gamma_s^2+\gamma_t^2\) with half the stated Dirichlet integral.
\end{proof}

\subsection{Disks carrying nonzero winding}

Use an oriented surface and a sequence with \(D=O(\log k)\), so
\(E=O_M(\log k)\). Outside the bad balls of
Section~\ref{sec:negative} the projection \(P^\circ\) is smooth, with
\begin{equation}\label{coarse}
            \int_{\rm exterior}|\nabla P^\circ|^2\dd V
                                   \le C_M(1+E).
\end{equation}
This follows by summing Lemma~\ref{wl} on the good balls
and using the bounded overlap. The bad balls can be taken with
radius \(r/k\) in the original metric. Their radii sum to
\(O_M((\log k)/k)\).

In a local oriented frame let \(z\) denote the unit doubled angle
of the projection. For disjoint disks covering all the bad balls
in their interiors, the one-form
\(j=\operatorname{Im}(\bar z\,\mathrm dz)+2\omega\) on the
exterior is global, with \(\mathrm dj=-2K\dd V\) and
\(|j|^2=2|\nabla P^\circ|^2\). In a frame over any such disk
\(B\) let \(m_B\) denote the winding on its positively oriented
boundary. Then
\begin{equation}\label{sumdegree}
   \int_{\partial B}j=2\pi m_B-2\int_B K\dd V,\qquad
                 \sum_B m_B=2\chi(M).
\end{equation}
The identities follow by Stokes on each disk for the connection
form, then on the exterior for \(j\), and by Gauss--Bonnet.
The same degree formula applies to a smooth section normalized
away from its zeros, as used in Section~\ref{sec:negative}.
In particular the initial collection cannot be empty.

For clarity we give the needed part of the growing balls argument
of Sandier~\cite{Sandier}. Start with twice the bad radii, merging
intersecting closed balls into one of radius the sum of the radii
with center on a minimizing segment. Fix \(0<\delta<1/2\).
Grow all radii at the same exponential rate until two balls touch,
merge as above, and continue to total radius \(k^{-1+\delta}\).
At each contact perform all ensuing mergers before assigning
windings. The swept annuli have disjoint interiors. Inside each
final disk use a common frame and shrink all incoming disks very
slightly, keeping the bad set strictly inside. Additivity of
winding on the intervening region shows that the new winding is
the sum of the incoming windings. Thus \(\sum |m_B|\) never
increases. For a circle
of radius \(\rho\), Cauchy--Schwarz and \eqref{sumdegree} give
\[
       \int_{\partial B}|\nabla P^\circ|^2\dd\Hh^1
                         \ge c |m_B|/\rho
\]
for all sufficiently small radii. Indeed the curvature integral is
\(O_M(\rho^2)\) and nonzero \(m_B\) have modulus at least one.
The elapsed logarithmic time is at least
\(\delta\log k-O_M(\log\log k)\). Integrating the last bound
and using \eqref{coarse} shows that at the final time
\(\sum |m_B|\le C_{M,\delta}\), with the bound also depending
on the chosen bound for \(D/\log k\).

\subsection{The cost on intermediate annuli}

The disks of zero winding can be retained as holes of total radii
at most \(k^{-1+\delta}\). We next justify the precise cost on
any sequence of annuli
\[
 {\cal R}_k=\{x:\rho_k<\operatorname{dist}(x,x_k)<e^T\rho_k\},
 \qquad \rho_k\to0,\qquad k^{-1+\delta}/\rho_k\to0 .
\]
Suppose that for every circle missing all the disks, the enclosed
total winding is a fixed integer \(m\). The annuli used below
will have \(\rho_k\ge k^{-1+\delta+\epsilon}\) for some fixed
\(\epsilon>0\). Then
\begin{equation}\label{ringcost}
 \liminf_k\int_{{\cal R}_k}G(\theta)|d|^2\dd V
    \ \ge\ \tfrac18\big(\pi\{m+(m-2)\ell_a\}T-C_a\big).
\end{equation}

Indeed, we may take a subsequence on which the left side is
attained and finite. In normal coordinates rescaled by \(\rho_k\)
the metrics converge smoothly to the Euclidean metric and the
frequencies \(k\rho_k\) diverge. We need to retain the winding,
including on annuli whose two boundary circles may meet small
disks. Use the cutoff \(\xi\) of Section~\ref{sec:negative}
and the tensor
\[
                B_k=\xi P^\circ+(1-\xi)I/2 .
\]
For a fixed compact subannulus its \(H^1\) norm in rescaled
coordinates is bounded. In fact the unit balls of \(g_k\) contributing
to it are eventually contained in \({\cal R}_k\). Their energies
sum to at most a constant times the bounded energy there. The
number of contributing bad centers is bounded by the same sum
divided by the fixed threshold in Lemma~\ref{wl}. The cutoff
therefore has bounded Dirichlet integral, and Lemma~\ref{wl}
controls the remaining derivative. The support of \(1-\xi\)
has vanishing rescaled area. By local compactness we obtain a
strong \(L^2_{\rm loc}\) limit \(P\) of projections in the sense
that \(P\) is a rank-one projection almost everywhere. The same
estimates on an exhaustion give finite total Dirichlet integral.

For each compactly supported angular profile \(h\),
\[
              h(\theta)(P_e-B_k)\longrightarrow0
                               \quad\text{in }L^2_{\rm loc}.
\]
To check this, on the support of \(h\), in the frame \(e,Je\)
equation \eqref{trace} gives, in the rescaled metric,
\[
       A_{12}=-\frac{\cot\theta}{k\rho_k}d_2,\qquad
       A_{22}=\frac{\cot\theta}{k\rho_k}d_1 .
\] On good balls integrate \(|A-P^\circ|^2\) using
Lemma~\ref{wl}. The resulting error on a compact subannulus is
\(O((1+\int_{{\cal R}_k}G|d|^2)/(k\rho_k)^2)\) for the
squared norm. On the discarded balls use their vanishing area.
The local form of Lemma~\ref{equid}, with compactly supported
tests, thus identifies the profile limit as \(\bar h P\).
Lemma~\ref{localcost} applies.

To read the winding, use the doubled-angle components of \(B_k\)
in a smooth radial frame. The current
\(\operatorname{Im}(\bar z_k\,\mathrm dz_k)\) tends to that
of \(P\) against smooth tests by strong local \(L^2\) convergence
and weak convergence of the derivatives. Outside a set of radii
of length at most \(2k^{-1+\delta}/\rho_k=o(1)\), the circles
avoid all the disks. On these circles \(B_k=P^\circ\) and the
integral of the current is \(2\pi m\). On the exceptional radii
their contribution to a compactly supported radial test tends
to zero by the local \(L^2\) bound on the currents. The limit has
the claimed winding for almost every radius. Lemmas~\ref{localcost}
and \ref{halfcharge} prove \eqref{ringcost}.

\subsection{Summation over scales}

Pass to a subsequence so that the number of final disks of nonzero
winding and their integer windings are fixed. Denote their centers
by \(x_i(k)\). We can also assume that all limits
\[
      t_{ij}=\lim_k
         \frac{-\log\operatorname{dist}(x_i(k),x_j(k))}{\log k}
\]
exist in \([0,\infty]\) for \(i\ne j\).
Split \((0,1-\delta)\) at these finitely many numbers. On each
open interval group \(i,j\) together if \(t_{ij}\) lies to the
right of an interior point. The relation is independent of that
point and is transitive by the triangle inequality. Let \(m\)
be the sum of the windings within a group.

In each interval keep a compact subinterval \([b,c]\) strictly
inside it. Around one center of each group of positive total
winding use the annulus of radii \(k^{-c},k^{-b}\).
Within a group all its charged disks are at distance \(o(k^{-c})\)
from that center, including their radii. Outside the group all
charged disks are much farther away than \(k^{-b}\).
Annuli of different groups are therefore disjoint. This also
holds across intervals. Smaller-scale groups refine larger-scale
ones, and their outer disks lie either inside the inner disk of
the parent or outside its outer disk. In particular every circle
in a chosen annulus avoiding the disks surrounds total winding \(m\).

Divide each annulus into
\(\lfloor(c-b)\log k/T\rfloor\) rings of fixed logarithmic width
\(T\), discarding a possible remainder. Estimate \eqref{ringcost}
holds up to \(o(1)\) uniformly over these rings, since otherwise
one could select a violating sequence. For positive integer \(m\),
\(m+(m-2)\ell_a\ge m(1-\ell_a)\).
The sum of the positive group windings in each interval is at
least \(2\chi(M)\). Taking \(T\) sufficiently large, we find
\[
 \liminf_k\frac{E}{\log k}
 \ \ge\ \frac{2\chi(M)}8
  \left(\pi(1-\ell_a)-\frac{C_a}{T}\right)\sum_{[b,c]}(c-b).
\]
First exhaust the intervals and let \(T\to\infty\). Then let
\(a\downarrow0\) and \(\delta\downarrow0\). Since the term
involving curvature in \eqref{positive} stays bounded, the asserted
inequality follows. On a nonorientable surface both the deficit
and the Euler characteristic double on the oriented cover.

\subsection{Zonal harmonics on the sphere}

\begin{proposition}\label{zonalsharp}
For the degree \(\ell\) zonal harmonics on the unit round sphere,
\[
          k(\pi L-4\pi k)=\frac{\pi}{2}\log k+O(1),
                       \qquad k=\sqrt{\ell(\ell+1)}.
\]
\end{proposition}

\begin{proof}
Let \(x\) be colatitude, \(h=\ell+1/2\),
\(y(x)=P_\ell(\cos x)\) with \(P_\ell(1)=1\), and
\(v=(\sin x)^{1/2}y\). The equation
\((\sin x\,y')'=-k^2\sin x\,y\) gives
\[
        v''+\left(h^2+\frac1{4\sin^2 x}\right)v=0 .
\]
For a sufficiently small absolute \(a>0\) all zeros of \(y\)
are in the interior of \(I=[a/h,\pi-a/h]\). Indeed, up to a
first zero in \([0,\pi/2]\) one has \(0\le y\le1\) by the
equation, then \(|y'|\le k^2\tan(x/2)\). Integrate from zero
and use parity for the other endpoint.

On \(I\) take a continuous phase
\(\phi=\arg(v'/h+\ii v)\). It is increasing, with
\[
        \phi'=h+q,\qquad q=\frac{\sin^2\phi}{4h\sin^2 x},
                     \qquad \int_I q\dd x=O(1).
\]
For any bounded piecewise continuous \(\pi\)-periodic \(b\) of
mean zero, its primitive is bounded. Integrating that primitive
against \(g\) by parts gives
\[
 \left|\int_I g(x)b(\phi(x))\dd x\right|
 \le \frac{C_b}{h}\left(\|g\|_\infty+\int_I |g'|\dd x\right)
\]
for \(C^1\) functions \(g\), since \(\phi'-h=q\).
Apply this to \(g(x)=\cos x\) and
\(b(t)=\pi(\lfloor t/\pi\rfloor+1/2)-t\).
The jumps of \(b(\phi)\) are of size \(\pi\) at precisely
the zeros \(x_j\) of \(y\), and the boundary weights \(\sin x\)
are \(O(1/h)\). Thus
\begin{align*}
 \pi\sum_j\sin x_j
    &=\int_I \sin x\,\phi'(x)\dd x+O(h^{-1})\\
    &=2h+\frac1{4h}\int_I\frac{\sin^2\phi}{\sin x}\dd x+O(h^{-1})
      =2h+\frac{\log h}{4h}+O(h^{-1}).
\end{align*}
In the last equality use the same estimate with
\(g(x)=1/\sin x\) and \(b(t)=\sin^2t-1/2\). The supremum and
total variation of \(g\) are \(O(h)\), and its integral is
\(2\log h+O(1)\). Since \(L=2\pi\sum_j\sin x_j\)
and \(h-k=O(h^{-1})\), the result follows.
\end{proof}

Taking even degrees, the harmonics descend to the projective plane.
Both the deficit and the Euler characteristic are halved. A constant
rescaling preserves \(D\) and changes \(\log k\) by a constant. This
proves the equality assertions of Theorem~\ref{logbound}.

\section{Sharp moments of the gradient on a nodal set}\label{moments}

The length estimate has a higher-dimensional counterpart when the
nodal integral is weighted by a power of the gradient. To see the
choice of normalization, consider \(u(x)=\cos(kx_1)\) on a flat
torus, with \(k\) an integer in coordinates of period \(2\pi\).
On a strip between two consecutive zeros, the integral of
\(|u|^p\) per unit transverse area is \(B_p/k\), where
\[
                 B_p=2\int_0^{\pi/2}\cos^p x\dd x .
\]
The two ends, counted with weight one half each, contribute
\(k^p\) to the corresponding integral of \(|\nabla u|^p\).
We show that this one-dimensional comparison gives opposite
inequalities on either side of \(p=1\).

Let \(M\) now be a smooth compact connected Riemannian manifold
of dimension \(n\ge2\), either closed or with smooth boundary.
In the latter case take one of the following conditions, with
\(\nu\) the outward normal and
\(\mathrm{II}(v,w)=\langle\nabla_v\nu,w\rangle\).
\begin{itemize}
\item Neumann data, with \(\mathrm{II}\ge0\).
\item Dirichlet data, with \(H_{\partial M}=\tr\mathrm{II}\ge0\).
\end{itemize}
Let \(-\Delta u=k^2u\), \(k>0\), for a nonzero real eigenfunction.
Write \(\Zr=\{x\in M^\circ:u(x)=0,\ \nabla u(x)\ne0\}\).
Use the measure \(\mu\) equal to hypersurface measure on \(\Zr\),
augmented in the Dirichlet case by half of the boundary measure.
Put \(S=\mu(M)\) and \(T_p=\int_M|\nabla u|^p\dd\mu\) for \(p>0\).

\begin{theorem}\label{power}
If \(\Ric\ge0\), then
\begin{alignat}{2}
 B_p T_p&\le k^{p+1}\int_M |u|^p\dd V
                     &\qquad& (1<p<\infty),\notag\\
 2T_1&= k^2\int_M |u|\dd V, &&\notag\\
 B_p T_p&\ge k^{p+1}\int_M |u|^p\dd V
       &&\left(0<p<1,\ p\ge\frac{n-2}{n-1}\right).
                                                        \label{pineq}
\end{alignat}
The middle identity holds for arbitrary Ricci curvature.
All constants are sharp. On a closed manifold equality for some
admissible \(p\ne1\) occurs precisely when the universal cover
splits isometrically as \(\R\times N\) and the lift of \(u\) is
\(a\cos(kx_1+b)\) in the line coordinate.
In addition, if \(\Ric\ge-\kappa g\),
\(\kappa\ge0\), then
\begin{equation}\label{two}
       T_2\le\frac{2k}{\pi}\left(k^2+\frac{\kappa}{2}\right)
                                    \int_M u^2\dd V .
\end{equation}
\end{theorem}

The identity at \(p=1\) on a closed manifold is the constant-test
case of the Sogge--Zelditch formula \cite{SZ}, related to the
identity of Dong \cite{Dong}. Hezari and Sogge \cite[(1), (7)]{HS}
bounded the second moment by \(C_M k^3\int_M u^2\dd V\) and used
it to control nodal measure. Here the same argument gives
\[
           S\ge \frac{\pi k}{8(1+\kappa/(2k^2))}
                            \frac{\|u\|_1^2}{\|u\|_2^2}.
\]
In particular the sharp leading constant is dimension independent.

\begin{corollary}\label{entropy}
Under the nonnegative Ricci curvature hypothesis, for either
range \(p\ne1\) of \eqref{pineq},
\begin{equation}\label{holder}
 S\ge k\left(\frac{2^p}{B_p}\right)^{1/(1-p)}
             \left(\frac{\|u\|_p}{\|u\|_1}\right)^{p/(1-p)}.
\end{equation}
At \(p=1\) the limiting lower bound is
\[
           S\ge \frac{k}{\exp(1)}
                \exp\left(-\int_M \rho\log\rho\dd V\right),
                  \qquad \rho=|u|/\|u\|_1.
\]
For \(n=2\) the limit at \(p=0\) gives \(S\ge kV/\pi\),
where \(V=\vol(M)\).
\end{corollary}

\begin{proof}
Take \(S<\infty\). The power mean inequality gives
\(T_p\ge T_1^p S^{1-p}\) for \(p>1\), with the reverse sign
for \(0<p<1\). Combining this with \eqref{pineq} gives
\eqref{holder}. For the first limit, differentiate the logarithm
of the expression inside the power \(1/(1-p)\), using
\[
     B_1=2,\qquad B'_1/B_1=\int_0^{\pi/2}\cos x\log(\cos x)\dd x
                                     =\log 2-1 .
\]
For the second limit, the interior zero set has volume zero by
unique continuation \cite{HSnodal}. In all cases the constants are
attained by the waves on the flat torus. On the product of an
interval and a flat torus the corresponding sine or cosine gives
the assertion for the boundary conditions as well.
\end{proof}

\subsection{Angular coefficients and their signs}

Return to the notation of \eqref{polar}. In dimension \(n\),
Cauchy--Schwarz on the block of \(H\) perpendicular to \(e\)
gives
\[
 |H|^2-\beta^2|He|^2
    \ge \sum_{a>1}H_{1a}^2+
          \frac{(H_{11}+k^2t)^2}{n-1}
    \ge \frac{|He+k^2te|^2}{n-1}.
\]
Consequently \eqref{bochner} implies
\begin{equation}\label{ntrace}
 M_0\ge \frac b{(n-1)\sin^2\theta}
               +\frac{\Ric(\nabla t,\nabla t)}{k^2 R^2}.
\end{equation}
Consider a field \(X_p=R^p(A\nabla\theta+B\nabla\log R)\).
The coefficient of \(k^2\) after removing \(R^p\) in its divergence
is \(A'\), apart from the regularization term. To obtain
\(k^2 t^p\), we take \(A'=h=\cos^p\theta\) and \(A(0)=0\).
The mixed term then vanishes precisely when
\begin{equation}\label{Bpode}
        B'+2\cot\theta\,(h+B)+(p-2)A=0.
\end{equation}
The solution bounded at zero can be written in the form
\begin{align}
  N&=(p\sin^2\theta-1)A+\sin\theta\cos\theta\, h,\notag\\
  F&=\frac1{\sin^2\theta}\int_0^\theta N(x)\dd x,\qquad
  B=-F-\cot\theta\,A,\notag\\
  Q&=-(p-1)B+\cot^2\theta\,(h+B)
    =(p-1-\cot^2\theta)F+\frac{\cot\theta}{\sin^2\theta}N .
                                                      \label{angmom}
\end{align}
Indeed \((F\sin^2\theta)'=N\) is equivalent to \eqref{Bpode}.
In particular \(B(0)=-1\), and \eqref{polar} gives
\begin{equation}\label{pdiv}
 \divg X_p= k^2 t^p-R^p\left(
       k^2(h+B)\delta^2/s^2+Q b+F M_0\right).
\end{equation}

\begin{lemma}\label{sign}
For \(0<\theta<\pi/2\), \(F,Q\) are positive if \(p>1\)
and vanish if \(p=1\). For \(0<p<1\) with \(p\ge(n-2)/(n-1)\),
\[
          F<0,\qquad Q+\frac{F}{(n-1)\sin^2\theta}<0.
\]
\end{lemma}

\begin{proof}
The two derivatives
\begin{align*}
 N'&=2\sin\theta\cos\theta
                   (p A-\sin\theta\cos^{p-1}\theta),\\
 (A-\sin\theta\cos^{p-1}\theta)'&=
                   (p-1)\sin^2\theta\cos^{p-2}\theta
\end{align*}
show that \(N'\), \(N\), \(F\) have the sign of \(p-1\).
For \(p\ne1\), monotonicity gives
\[
      \cot^2\theta\, |F|
         \le \theta\cot\theta\,
                      \frac{\cot\theta}{\sin^2\theta}|N|
         <\frac{\cot\theta}{\sin^2\theta}|N|.
\]
This proves the claim for \(p>1\) by \eqref{angmom}. For \(p<1\)
write
\[
 Q+\frac{F}{(n-1)\sin^2\theta}
  =\left(p-1+\frac1{n-1}\right)F
        -\frac{n-2}{n-1}\cot^2\theta\,F
                     +\frac{\cot\theta}{\sin^2\theta}N.
\]
The first term is nonpositive in the specified range, and the
last two have negative sum.
\end{proof}

\subsection{Flux at the nodal set and the boundary}

\begin{proof}[Proof of Theorem~\ref{power}]
Fix \(\delta>0\). By \eqref{ntrace}, \eqref{pdiv} and
Lemma~\ref{sign}, when \(\Ric\ge0\) the divergence is bounded
above for \(p>1\), and below for \(p<1\) in the stated range, by
\[
               k^2 t^p-k^2 R^p(h+B)\delta^2/s^2 .
\]
At \(p=1\) the field is \(-\nabla t\), regardless of \(\Ric\).
For \(p=2\), direct integration yields
\(F=(1-\theta\cot\theta)/2\le1/2\). When
\(\Ric\ge-\kappa g\), it therefore suffices to add
\(\kappa|\nabla u|^2/(2k^2)\) to the upper bound.

The two outward fluxes across an interior regular zero sum to
\begin{equation}\label{pflux}
             B_p s_\delta^{p-1}|\nabla u| .
\end{equation}
On the exterior boundary the normal flux in the Neumann case is
\[
        -F R^p \partial_\nu\log R
           =\frac{F R^{p-2}}{k^2}
                      \mathrm{II}(\nabla u,\nabla u).
\]
Here we used \(\partial_\nu t=0\) and differentiated the Neumann
condition tangentially. For Dirichlet data the normal flux is
\[
    \tfrac12 B_p s_\delta^{p-1}|\nabla u|
                      + F R^p \beta^2 H_{\partial M}.
\]
Indeed \(\partial_\nu t=-|\nabla u|\) at a regular boundary
point and \(\hess u(\nu,\nu)=-H_{\partial M}\partial_\nu u\),
so \(\partial_\nu\log R=-\beta^2 H_{\partial M}\).
The terms containing \(F\) have the sign of \(p-1\), and may
be discarded in both inequalities.

For clarity, the total divergence here is integrated separately
on the two sign sets. To justify the formulas first use a compactly
supported interior test function. Near the singular zeros, multiply
it by a smooth increasing cutoff in
\((u^2+|\nabla u|^2)/\varepsilon^2\), zero below one and one
above four. The remaining interface is regular, so ordinary
integration by parts applies. For fixed \(\delta\),
\(|X_p|\le C_\delta|\nabla u|\) since the differentiated
variables have this bound. The cutoff derivative is
\(O(1/\varepsilon)\) on its support and its product with \(X_p\)
tends to zero in \(L^1\) by dominated convergence. The divergence
on the sign sets is bounded for fixed \(\delta\), and the
nonnegative interface flux \eqref{pflux} passes to the limit by
monotone convergence for nonnegative tests.

Finally, let the test increase to one using a cutoff in the inward
boundary distance. In collar coordinates the resulting normal
fluxes converge by dominated convergence to the boundary expressions
above. At zeros with vanishing gradient the field tends to zero,
and at regular boundary zeros for Neumann data the two one-sided
normal limits coincide. This proves the integrated formulas also
when interior nodal sheets approach the boundary.

As \(\delta\downarrow0\) the integral of
\(R^p(h+B)\delta^2/s^2\) tends to zero by dominated convergence,
since \(h+B=0\) at zero angle. The retained nodal and Dirichlet
terms converge to \(B_p k^{1-p} T_p\), monotonically for \(p<1\).
For \(p>1\) they are dominated by the corresponding expressions
at \(\delta=1\), already integrable by the flux argument.
The additional curvature term in the bound for \(p=2\) integrates
to \((\kappa/2)\int_M u^2\dd V\) by the eigenvalue equation.
This proves \eqref{pineq} and \eqref{two}.

Suppose now that \(M\) is closed, \(\Ric\ge0\), and equality
holds for an admissible \(p\ne1\). On each compact subset of the
regular set of \eqref{coordinates} every term in the divergence
calculation converges smoothly. The strict sign in
Lemma~\ref{sign} forces \(\nabla R=0\) there. Indeed, after
\eqref{ntrace} the coefficient of \(b\) has strict sign, and
all the other discarded terms have the same sign in the integral.
Since the regular set is dense, \(R\) is a positive constant.
The remaining term \(F M_0\) then forces \(M_0=0\) there, with
\(\delta=0\). By \eqref{bochner} and \(\tr H=-k^2 t\),
\(\hess u=-k^2u\,e^\flat\otimes e^\flat\) on the regular set.
In particular \(e\) is locally parallel. The smooth tensor
\[
        \frac{\mathrm du\otimes\mathrm du-u\hess u}{k^2R^2}
\]
is therefore a parallel rank-one orthogonal projection with an
index raised, by continuity from this set. On the universal cover
its image has a global parallel unit section. Its dual is exact,
and the complete flow of the section identifies the cover
isometrically with the product of the line and a level set of
the resulting potential. The lifted eigenfunction is constant
on each such level set and solves \(u''=-k^2u\) along the line.

Conversely for such a wave the angle \(\theta\) is uniformly
distributed on \([0,\pi/2]\) with respect to normalized volume.
Indeed the field \(\psi(\theta)e\) in Lemma~\ref{equid} has
divergence \(-k\psi'(\theta)\) away from the critical and nodal
hypersurfaces and extends across them as a locally Lipschitz
field. Thus \(\int_M|u|^p\dd V=|a|^p V B_p/\pi\), with
\(V=\vol(M)\). Since \(|\nabla u|=k|a|\) on the zeros,
the identity at \(p=1\) gives \(S=kV/\pi\), and equality follows
in all the moment comparisons.
\end{proof}

\section*{Formal verification}

The partial \href{https://github.com/GhoulRabbit/sharp-nodal-length-lower-bound/tree/v2.1/lean}{Lean 4.19.0 formalization}
now has 116 modules, up from 52 in
\href{https://github.com/GhoulRabbit/sharp-nodal-length-lower-bound/tree/v2.0}{version 2.0}.
The \href{https://github.com/GhoulRabbit/sharp-nodal-length-lower-bound/blob/v2.1/lean/Audit148.log}{audit}
checks the axiom dependencies of 86 selected declarations.

For a closed surface we start with finitely many parameter squares,
positive branches solving the eigenvalue equation, local isothermal
coordinates at regular points and compatible pairings of the sides.
Lean constructs the area and edge measures and proves the Green
identities used for the length and moment bounds. Constructing such
a decomposition on a given surface and identifying the edge sum
with Hausdorff length remain geometric steps.

In dimension \(n\ge2\) the \href{https://github.com/GhoulRabbit/sharp-nodal-length-lower-bound/blob/v2.1/lean/README.md}{region model}
assumes the geodesic jets and Ricci commutation identity almost
everywhere, normal trace data and the regularized Green identities.
With the respective curvature hypotheses Lean proves
\eqref{pineq}, \eqref{two} and the measure and entropy bounds.
For a closed region with nonnegative Ricci curvature and admissible
\(p\ne1\), equality in \eqref{pineq} is equivalent in this model to
\(\Ric(e,e)=0\) and \(H=-k^2t\,e^\flat\otimes e^\flat\)
almost everywhere, with \(t=|u|\) and \(H=\hess t\).
The passage to a splitting of the universal cover is proved on paper.

The earlier logarithmic argument still assumes elliptic estimates
and annular data. The sharp logarithmic and curvature remainders,
the global equality criterion for the curvature bound, the additive
gap and the spectral examples remain paper proofs.

\Needspace{7\baselineskip}
\section*{Acknowledgment}

I asked for further problems of substantial mathematical interest
and encouraged looking for connections across topics. I singled
out this paper for formal verification and encouraged strengthening
earlier results where possible. Astra, an AI assistant from OpenAI,
selected the nodal length problem, developed the angular estimates
and the rigidity arguments, found the connection to unoriented
line fields, derived the sharp coefficients and the additive gap,
checked the proofs and examples, prepared the Lean files and
drafted the manuscript and its revisions.

\end{document}